\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,citecolor=green!50!black,linkcolor=blue!70!black,urlcolor=blue!70!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{thmalph}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}
\newtheorem*{definition}{Definition}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\braket}[2]{\langle#1|#2\rangle}
\newcommand{\ketbra}[2]{|#1\rangle\langle#2|}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\vecop}{\operatorname{vec}}
\newcommand{\SWAP}{\mathrm{SWAP}}
\newcommand{\CSWAP}{\mathrm{CSWAP}}
\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\CCZ}{\mathrm{CCZ}}
\newcommand{\RM}{\mathrm{RM}}
\newcommand{\one}{\mathbf{1}}

\title{Exponential lower bounds on approximate\\ stabilizer rank of $T$ states}
\author{Yinchen Liu\thanks{Tsinghua University. \href{mailto:liuyinch23@mails.tsinghua.edu.cn}{\texttt{liuyinch23@mails.tsinghua.edu.cn}}}
\and
Huanyi Zhou\thanks{Tsinghua University. \href{mailto:zhouhuan24@mails.tsinghua.edu.cn}{\texttt{zhouhuan24@mails.tsinghua.edu.cn}}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Assuming the planar correlation theorem from OpenAI's preprint on arithmetic tensor geometry, we prove an exponential lower bound on the approximate stabilizer rank of tensor powers of $\ket{T} = (\ket{0} + e^{i\pi/4}\ket{1})/\sqrt{2}$.
For every $n \ge 1$, any nonzero $n$-qubit vector of stabilizer rank $r$ has fidelity at most $r\,2^{-n/384}$ with $\ket{T}^{\otimes n}$; in particular, approximating $\ket{T}^{\otimes n}$ within Euclidean error $\delta < 1$ requires at least $(1 - \delta^2)\,2^{n/384}$ stabilizer states.
This extends the exponent $1/384$ of Liu and Zhou from exact to approximate decompositions.
The proof uses Clifford averaging to reduce to small error, an eight-qubit Reed--Muller code to convert $\ket{T}^{\otimes 8}$ into a $\CCZ$ state, and random qubit permutations and random Clifford unitaries to control propagated errors on the same reflected equilateral triangles.
\end{abstract}

\medskip
\noindent\textbf{AI disclosure.} We had previously used planar Euclidean spectral points~\cite{OAI26b} to lower-bound exact stabilizer rank~\cite{LZ26}. After ChatGPT pointed out that OpenAI's December 11, 2026 preprint \emph{Arithmetic tensor geometry}~\cite{OAI26d} provides a correlation version of that framework, we prompted ChatGPT (GPT-6.3 Astra) to extend our approach to approximate stabilizer rank and obtained an initial proof. We also used ChatGPT for simplifying parts of the argument, literature search, and drafting text. We revised the manuscript, verified all proofs and citations, and take full responsibility for the paper.

\section{Introduction}

Stabilizer circuits can be simulated efficiently on a classical computer by the Gottesman--Knill theorem~\cite{Got99,AG04}. Supplementing them with copies of the single-qubit magic state $\ket{T} = (\ket{0} + e^{i\pi/4}\ket{1})/\sqrt{2}$ achieves universal quantum computation through magic-state injection of the gate $T = \diag(1, e^{i\pi/4})$~\cite{ZLC00,BK05}. One standard approach to simulating circuits with $n$ non-Clifford $T$ gates is to express $\ket{T}^{\otimes n}$ as a linear combination of stabilizer states~\cite{BSS16,BG16,BBCC19}.
Bravyi and Gosset showed that a stabilizer decomposition approximating $\ket{T}^{\otimes n}$ within Euclidean error $\delta$ suffices for classical sampling from the circuit's output distribution within $O(\delta)$ total variation distance. Given such a decomposition, their algorithm runs in time linear in the number of stabilizer terms and polynomial in the circuit
size and $1/\delta$~\cite{BG16,BBCC19}.

To state our result precisely, recall that on the $n$-qubit space $(\C^2)^{\otimes n}$ with computational basis $\{\ket{x} : x \in \F_2^n\}$, the single-qubit Pauli operators act on $b \in \{0, 1\}$ by $I\ket{b} = \ket{b}$, $X\ket{b} = \ket{1-b}$, $Z\ket{b} = (-1)^b\ket{b}$, and $Y = iXZ$. The $n$-qubit Pauli group consists of tensor products of these operators with phases in $\{\pm 1, \pm i\}$, a \emph{Clifford unitary} normalizes this group, and a pure $n$-qubit state is a \emph{stabilizer state} if it has the form $C\ket{0}^{\otimes n}$ for a Clifford unitary $C$~\cite{Got99,AG04}. Stabilizer operations comprise Clifford unitaries, preparations of stabilizer states, and Pauli measurements with classical feedforward. For a nonzero vector $\ket{\psi} \in (\C^2)^{\otimes n}$, its \emph{exact stabilizer rank} $\chi(\ket{\psi})$ is the smallest integer $r$ such that
\[
\ket{\psi} = \sum_{i=1}^r c_i \ket{s_i}, \qquad c_i \in \C,
\]
for $n$-qubit stabilizer states $\ket{s_i}$, and we set $\chi(0) = 0$. For a unit vector $\ket{\psi}$ and $0 \le \delta < 1$, its \emph{approximate stabilizer rank} is
\[
\chi_\delta(\ket{\psi}) = \min\bigl\{\chi(\ket{v}) : \norm{\ket{v} - \ket{\psi}}_2 \le \delta\bigr\},
\]
where $\ket{v}$ need not be normalized. For any nonzero $\ket{v} \in (\C^2)^{\otimes n}$, we also write
\[
F_n(\ket{v}) = \frac{|\braket{T^{\otimes n}}{v}|^2}{\norm{\ket{v}}_2^2}
\]
for its fidelity with $\ket{T}^{\otimes n}$.

The best known decompositions of $\ket{T}^{\otimes n}$ remain exponential in $n$, with upper-bound exponents $(\log_2 3)/4 \approx 0.3962$ in the exact setting~\cite{QPG21} and $-\log_2 \cos^2(\pi/8) \approx 0.2284$ in the approximate setting~\cite{BG16}. For lower bounds, algebraic and probabilistic methods gave only polynomial bounds, improving from $\Omega(\sqrt{n})$~\cite{BSS16} to $\Omega(n)$~\cite{PSV22,Lab22} for exact rank and to nearly quadratic bounds~\cite{MT24} reaching $\Omega(n^2/\log n)$~\cite{SL26} for approximate rank at any fixed error $0 \le \delta < 1$. Recently, Liu and Zhou~\cite{LZ26} obtained the first exponential lower bounds for exact decompositions. Combining the tripartite stabilizer normal form~\cite{BFG06} with OpenAI's planar Euclidean spectral point theorem~\cite{OAI26b}, they proved $\chi(\ket{T}^{\otimes n}) \ge 2^{n/384}$ for every $n \ge 1$, and raised the exponent to $0.0656$ using semidirect sums of tensors and rectangular matrix multiplication.

These exact lower bounds do not imply that the approximate stabilizer rank of $\ket{T}^{\otimes n}$ stays exponential at constant error.
Even for product states, exact and approximate stabilizer rank can be maximally separated: for any fixed $0 < \delta < 1$, Lovitz and Steffan constructed $n$-qubit product states with exact stabilizer rank $2^n$ and $\delta$-approximate stabilizer rank one~\cite[Proposition~3.7]{LS22}.
Spectral points are scale invariant and defined through exact tensor restrictions, so they are not continuous under norm perturbations. In a subsequent preprint~\cite{OAI26d}, OpenAI proved a correlation inequality (Theorem~\ref{thm:A} below): if a tensor has normalized overlap $\gamma$ with a product of EPR states, then the supremum of its planar Euclidean spectral values is at least $\gamma^2$ times the value of that EPR product. To apply this bound to stabilizer rank, we must handle arbitrary correlated errors across all $n$ qubits of an approximant $\ket{v}$ to $\ket{T}^{\otimes n}$, which can otherwise destroy the overlap with an EPR product. We show how to control these errors and extend the exponent $1/384$ of~\cite{LZ26} to every Euclidean error $\delta < 1$.

\begin{theorem}\label{thm:main}
Under Theorem~\ref{thm:A} below, for every integer $n \ge 1$ and every nonzero $n$-qubit vector $\ket{v}$,
\[
F_n(\ket{v}) \le \chi(\ket{v})\, 2^{-n/384}.
\]
In particular, for every $0 \le \delta < 1$ and every integer $n \ge 1$,
\[
\chi_\delta(\ket{T}^{\otimes n}) \ge (1 - \delta^2)\, 2^{n/384}.
\]
\end{theorem}

Our proof uses the same reflected unit equilateral triangles as~\cite{LZ26}. Taking tensor powers of $\ket{v}$ and applying the Clifford averaging lemma of Kalra and Sinha~\cite[Sec.~5]{KS26} reduces Theorem~\ref{thm:main} to states close to $\ket{T}^{\otimes 8m}$. We then extend the controlled-swap state of~\cite{LZ26} to multiple control qubits so that, on the reflected triangles, contracting two copies yields the identity operator (a product of EPR states) plus swap terms of strictly smaller spectral value. Each controlled swap is prepared on an eight-qubit block via a Reed--Muller code converting $\ket{T}^{\otimes 8}$ into $\ket{\CCZ}$, which also maps perturbations of $\ket{T}^{\otimes 8m}$ to structured Pauli errors. Finally, random qubit permutations and random Clifford unitaries ensure that after subtracting the low-weight swap terms by subadditivity, the remaining operator is close to the identity in Frobenius norm, so that Theorem~\ref{thm:A} applies.

\paragraph{Concurrent work.}
Ryan~\cite{Rya26} and Labib~\cite{Lab26} both obtain exponential lower bounds on the approximate stabilizer rank of $\ket{T}^{\otimes n}$ and $\ket{\CCZ}^{\otimes n}$ at exponentially small error.
Ryan uses OpenAI's adelic comparison theorem together with the continuity and ordinary-sum rules of~\cite[Theorem~A.1 and Sec.~A9]{OAI26c}.
Labib applies the planar stability inequality of~\cite{OAI26d} to two crossing identity wires and proves an asymptotic base-two exponent of at least $1/448$ for $\ket{T}^{\otimes n}$ at error $2^{-n/6}$.
Combining the $\CCZ$ bound with Yuchen Liu's rank-preserving error reduction~\cite[Theorem~1(b)]{Liu26}, Labib obtains an exponential lower bound for $\ket{T}^{\otimes n}$ at every fixed error $0 \le \delta < 1$; the same reduction also applies to Ryan's $\CCZ$ bound.

Independently, Lu and Ding~\cite{LD26} use the planar correlation theorem of~\cite{OAI26d} to prove the stronger fidelity bound $F_n(\ket{v}) \le \chi(\ket{v})\,2^{-561n/162500}$.
They combine the Clifford averaging argument of Kalra and Sinha~\cite{KS26} with a $19$-qubit symplectic encoding and two extra points in the plane to handle error labels.
By contrast, our construction stays on the five-point geometry of~\cite{LZ26} using eight-qubit Reed--Muller blocks and retains the exponent $1/384$.

\medskip
Section~\ref{sec:proof-main} proves Theorem~\ref{thm:main}. In Appendices~\ref{app:rm} and~\ref{app:perm}, we prove the Reed--Muller construction of controlled swaps and the tail bound for random permutations.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

We first recall planar spectral points and the multi-control swap witness (Section~\ref{subsec:spectral}), then reduce Theorem~\ref{thm:main} to high-fidelity states via Clifford averaging (Section~\ref{subsec:reduction}), and finally bound the propagated errors (Section~\ref{subsec:errors}).

\subsection{Planar spectral points}\label{subsec:spectral}

We work in Strassen's asymptotic spectrum of tensors~\cite{Str88}, whose multipartite entanglement interpretation was developed in~\cite{CVZ23}. Fix a finite set $S$ with $|S| \ge 2$ parties. A tensor on $S$ is an element of $\bigotimes_{x \in S} V_x$ for finite-dimensional complex vector spaces $V_x$. For two tensors $U \in \bigotimes_{x \in S} V_x$ and $V \in \bigotimes_{x \in S} W_x$, we form their direct sum $U \oplus V \in \bigotimes_{x \in S} (V_x \oplus W_x)$ by placing them on orthogonal summands at each party, and their tensor product $U \otimes V \in \bigotimes_{x \in S} (V_x \otimes W_x)$ by pairing the local spaces at each party. We call $U$ a \emph{restriction} of $V$ if there exist local linear maps $L_x \colon W_x \to V_x$ such that $U = (\bigotimes_{x \in S} L_x) V$. Throughout, we write $U, V$ for general tensors and reserve ket notation $\ket{\cdot}$ for quantum states regarded as tensors.

We next recall Strassen's definition of spectral points.

\begin{definition}[Spectral point]
A \emph{spectral point} on $S$ is a function $\phi$ assigning a nonnegative real number to every tensor on $S$ such that $\phi(U) \le \phi(V)$ whenever $U$ is a restriction of $V$, and
\[
\phi(0) = 0, \qquad \phi(1) = 1, \qquad \phi(U \oplus V) = \phi(U) + \phi(V), \qquad \phi(U \otimes V) = \phi(U)\phi(V),
\]
where $1$ denotes the unit scalar in $\bigotimes_{x \in S} \C$.
\end{definition}

It follows that $\phi$ is invariant under nonzero rescaling and invertible local linear maps, takes the value $1$ on every nonzero product tensor, and is subadditive ($\phi(U + V) \le \phi(U) + \phi(V)$) because $U + V$ is a restriction of $U \oplus V$.

\paragraph{Spectral points and distances.}
For distinct parties $x, y \in S$, write $\ket{E_{xy}} = \ket{00} + \ket{11}$ for the unnormalized Einstein--Podolsky--Rosen (EPR) state shared between $x$ and $y$ (with $\C^1$ at every other party in $S$). Given a spectral point $\phi$ on $S$, we define the \emph{spectral distance} by $d_\phi(x, y) = \log_2 \phi(\ket{E_{xy}})$ for $x \neq y$ and $d_\phi(x, x) = 0$. This function is a pseudometric taking values in $[0, 1]$. Indeed, symmetry is immediate, restricting $\ket{E_{xy}}$ to $\ket{00}$ shows $\phi(\ket{E_{xy}}) \ge 1$, and subadditivity shows $\phi(\ket{E_{xy}}) \le \phi(\ket{00}) + \phi(\ket{11}) = 2$. Moreover, contracting party $y$ of $\ket{E_{xy}} \otimes \ket{E_{yz}}$ with the local functional $\ket{i}\ket{j} \mapsto \one_{i=j}$ produces $\ket{E_{xz}}$, so monotonicity and multiplicativity imply the triangle inequality.

For a finite noncollinear set $J \subset \R^2$, let $W(J)$ denote the half-perimeter of its convex hull. We use the following consequence of~\cite{OAI26b,OAI26d}.

\medskip
{\setlength{\fboxsep}{8pt}%
\noindent\fcolorbox{black!35}{white}{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{thmalph}[Planar Euclidean spectral points and correlation~\cite{OAI26b,OAI26d}]\label{thm:A}
There is a nonempty family $\mathcal{F}$ of compatible systems $(\phi_J)_J$ of spectral points, indexed by finite noncollinear sets $J \subset \R^2$, such that in every system:
\begin{enumerate}
\item $W(J)\, d_{\phi_J}(x, y) = \norm{x - y}_2$ for all $x, y \in J$;
\item for every noncollinear $I \subseteq J$ and every tensor $U$ on $I$ (with $\C^1$ on $J \setminus I$), $\phi_I(U)^{W(I)} = \phi_J(U)^{W(J)}$.
\end{enumerate}
Moreover, for every finite noncollinear set $J \subset \R^2$, every tensor $D$ on $J$ that is a product of pairwise EPR states (with $\C^1$ factors allowed), and every nonzero tensor $U$ on $J$ of the same format with normalized overlap
\[
\gamma(U, D) = \frac{|\langle U, D \rangle|}{\norm{U}_F \norm{D}_F} > 0,
\]
one has
\begin{equation}\label{eq:correlation}
\sup_{(\phi_J)_J \in \mathcal{F}} \phi_J(U) \ge \gamma(U, D)^2\, \phi_J(D),
\end{equation}
where $\phi_J(D)$ is independent of the choice of system in $\mathcal{F}$.
\end{thmalph}
\end{minipage}%
}}
\medskip

To deduce Theorem~\ref{thm:A} from~\cite{OAI26d}, let $\mathcal{F}$ consist of the restrictions of all ordinary complex spectral systems on the plane~\cite[Theorem~1.1]{OAI26d} to finite noncollinear sets; setting $H = W(J)\log_2\phi_J$ gives properties~(1) and~(2). By~\cite[Theorem~5.8]{OAI26d}, the modular spectral $2$-flat hypothesis of~\cite[Theorem~8.3]{OAI26d} holds. Applying the latter over $\C$ to $D$, whose EPR endpoints have convex hull of half-perimeter at most $W(J)$, yields
\[
\sup_H H(U) + W(J)\log_2\bigl(\gamma(U,D)^{-2}\bigr) \ge H(D).
\]
Dividing by $W(J)$ and exponentiating gives~\eqref{eq:correlation}.

\paragraph{The stabilizer rank bound.}
We now derive the stabilizer rank bound on a unit equilateral triangle and extend it to contractions across a shared party. Let $I_1 = \{A, B, C\} \subset \R^2$ be a unit equilateral triangle, with half-perimeter $W_\triangle := W(I_1) = 3/2$. For nonnegative integers $n_A, n_B, n_C$, write $V_{n_A, n_B, n_C} = \C^{2^{n_A}} \otimes \C^{2^{n_B}} \otimes \C^{2^{n_C}}$ for the space carrying $n_A, n_B, n_C$ qubits at $A, B, C$, respectively, and write $\ket{\mathrm{GHZ}} = \ket{000} + \ket{111} \in V_{1,1,1}$ for the unnormalized three-party GHZ state.

Suppose $\phi$ is a spectral point on $I_1$ with $W_\triangle\, d_\phi(x, y) = \norm{x - y}_2$. Then every distinct pair $x, y \in I_1$ satisfies $\phi(\ket{E_{xy}}) = 2^{2/3}$. Because $\ket{\mathrm{GHZ}} = \ket{000} + \ket{111}$ decomposes as $1 \oplus 1$, additivity implies $\phi(\ket{\mathrm{GHZ}}) = 2$. By the tripartite stabilizer classification of Bravyi, Fattal, and Gottesman~\cite[\S VI, Thm.~5]{BFG06}, local Clifford unitaries transform every stabilizer state $\ket{s} \in V_{n_A, n_B, n_C}$ (up to a nonzero scalar) into a product of $p$ EPR pairs across distinct parties, $g$ copies of $\ket{\mathrm{GHZ}}$, and unentangled local stabilizer states, with $2p + 3g \le n_A + n_B + n_C$. By scale invariance and multiplicativity,
\[
\phi(\ket{s}) = (2^{2/3})^p 2^g = 2^{(2p+3g)/3} \le 2^{(n_A + n_B + n_C)/3}.
\]
Now let $\ket{v} \in V_{n_A, n_B, n_C}$ and write a minimal stabilizer decomposition. By subadditivity and scale invariance, as in~\cite{LZ26},
\begin{equation}\label{eq:tripartite-bound}
\phi(\ket{v}) \le \chi(\ket{v})\, 2^{(n_A + n_B + n_C)/3} \qquad (\ket{v} \in V_{n_A, n_B, n_C}).
\end{equation}

To bound bipartite operators produced by contracting two tripartite states across $C$, we reflect $I_1 = \{A, B, C\}$ centrally about $C$ to obtain $I_2 = \{A', B', C\}$ and set $J = I_1 \cup I_2 = \{A, B, A', B', C\}$, as shown in Figure~\ref{fig:placement}. The outer vertices form a rectangle of sides $AB = A'B' = 1$ and $AB' = BA' = \sqrt{3}$, with diagonals $AA' = BB' = 2$ and half-perimeter $W := W(J) = 1 + \sqrt{3}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.18]
  \begin{scope}[xshift=0cm]
    \coordinate (C)  at (0, 0);
    \coordinate (A)  at (-0.50, 0.866);
    \coordinate (B)  at (0.50, 0.866);
    \coordinate (Bp) at (-0.50, -0.866);
    \coordinate (Ap) at (0.50, -0.866);

    \draw[black!75, thick] (A) -- (B) -- (C) -- cycle;
    \draw[black!75, thick] (Ap) -- (Bp) -- (C) -- cycle;
    \foreach \p in {A,B,C,Ap,Bp} { \fill (\p) circle (1.3pt); }

    \node[above left, font=\small]  at (A)  {$A$};
    \node[above right, font=\small] at (B)  {$B$};
    \node[right=2pt, font=\small]   at (C)  {$C$};
    \node[below left, font=\small]  at (Bp) {$B'$};
    \node[below right, font=\small] at (Ap) {$A'$};

    \node[above=0pt, font=\footnotesize] at (0, 0.866) {$1$};
    \node[left=1pt, font=\footnotesize]  at (-0.26, 0.38) {$1$};
    \node[font=\footnotesize, align=center] at (0, -1.45) {Equilateral placement};
  \end{scope}

  \begin{scope}[xshift=3.45cm]
    \coordinate (A)  at (-0.50, 0.866);
    \coordinate (B)  at (0.50, 0.866);
    \coordinate (Bp) at (-0.50, -0.866);
    \coordinate (Ap) at (0.50, -0.866);

    \draw[black!20, densely dotted] (A) -- (B) -- (Ap) -- (Bp) -- cycle;
    \draw[blue!65!black, thick] (A) -- (Ap);
    \draw[blue!65!black, thick] (B) -- (Bp);
    \foreach \p in {A,B,Ap,Bp} { \fill (\p) circle (1.3pt); }

    \node[above left, font=\small]  at (A)  {$A$};
    \node[above right, font=\small] at (B)  {$B$};
    \node[below left, font=\small]  at (Bp) {$B'$};
    \node[below right, font=\small] at (Ap) {$A'$};

    \node[blue!65!black, font=\footnotesize] at (0.34, 0.34) {$2$};
    \node[font=\footnotesize, align=center] at (0, -1.45) {Identity pairs (length $2$)};
  \end{scope}

  \begin{scope}[xshift=6.90cm]
    \coordinate (A)  at (-0.50, 0.866);
    \coordinate (B)  at (0.50, 0.866);
    \coordinate (Bp) at (-0.50, -0.866);
    \coordinate (Ap) at (0.50, -0.866);

    \draw[black!20, densely dotted] (A) -- (B) -- (Ap) -- (Bp) -- cycle;
    \draw[red!70!black, thick, dashed] (A) -- (Bp);
    \draw[red!70!black, thick, dashed] (B) -- (Ap);
    \foreach \p in {A,B,Ap,Bp} { \fill (\p) circle (1.3pt); }

    \node[above left, font=\small]  at (A)  {$A$};
    \node[above right, font=\small] at (B)  {$B$};
    \node[below left, font=\small]  at (Bp) {$B'$};
    \node[below right, font=\small] at (Ap) {$A'$};

    \node[red!70!black, left=1pt, font=\footnotesize] at (-0.50, 0) {$\sqrt{3}$};
    \node[font=\footnotesize, align=center] at (0, -1.45) {Swap pairs (length $\sqrt{3}$)};
  \end{scope}

  \begin{scope}[xshift=10.35cm]
    \coordinate (A)  at (-0.50, 0.866);
    \coordinate (B)  at (0.50, 0.866);
    \coordinate (Bp) at (-0.50, -0.866);
    \coordinate (Ap) at (0.50, -0.866);

    \draw[black!20, densely dotted] (A) -- (B) -- (Ap) -- (Bp) -- cycle;
    \draw[teal!70!black, very thick] (A) -- (B);
    \foreach \p in {A,B,Ap,Bp} { \fill (\p) circle (1.3pt); }

    \node[above left, font=\small]  at (A)  {$A$};
    \node[above right, font=\small] at (B)  {$B$};
    \node[below left, font=\small]  at (Bp) {$B'$};
    \node[below right, font=\small] at (Ap) {$A'$};

    \node[teal!70!black, above=0pt, font=\footnotesize] at (0, 0.866) {$1$};
    \node[font=\footnotesize, align=center] at (0, -1.45) {Side $AB$ (length $1$)};
  \end{scope}
\end{tikzpicture}
\caption{The reflected unit equilateral triangles $ABC$ and $A'B'C$ ($J = \{A, B, A', B', C\}$, half-perimeter $W = 1 + \sqrt{3}$) and the three distances on the outer rectangle: diagonals $AA', BB'$ of length $2$, vertical sides $AB', BA'$ of length $\sqrt{3}$, and horizontal side $AB$ of length $1$.}
\label{fig:placement}
\end{figure}

For finite-dimensional Hilbert spaces $\mathcal{H}_A$ and $\mathcal{H}_B$, identify operators on $\mathcal{H}_{AB} = \mathcal{H}_A \otimes \mathcal{H}_B$ with tensors on $J$ (with $\C^1$ at $C$) via the vectorization map
\[
\vecop\Bigl(\sum_{a,b} O_{a,b} \ket{a}_{AB}\bra{b}_{AB}\Bigr) = \sum_{a,b} O_{a,b} \ket{a}_{AB}\ket{b}_{A'B'} \otimes 1_C.
\]
This isomorphism preserves inner products, so $\langle \vecop(M), \vecop(N)\rangle = \Tr(M^\dagger N)$ and $\norm{\vecop(M)}_F = \norm{M}_F$, and satisfies
\begin{equation}\label{eq:vec-rules}
\begin{aligned}
\vecop(L O R) &= (L_{AB} \otimes R^\top_{A'B'}) \vecop(O), \\
\vecop\bigl(\Tr_C(\ket{\psi_1}\bra{\psi_2})\bigr) &= \bigl(I_{ABA'B'} \otimes \bra{\Phi_C}\bigr)\bigl(\ket{\psi_1}_{ABC} \otimes \ket{\overline{\psi_2}}_{A'B'C}\bigr),
\end{aligned}
\end{equation}
where $\bra{\Phi_C}(\ket{z}_C \ket{z'}_C) = \one_{z = z'}$ is a local linear contraction at $C$. Now let $\ket{\psi_1}, \ket{\psi_2} \in V_{n_A, n_B, n_C}$ and fix any system $(\phi_J)_J \in \mathcal{F}$. Since $W(I_1) = W(I_2) = 3/2$ and complex conjugation preserves stabilizer rank, by monotonicity under restriction, multiplicativity, compatibility (Theorem~\ref{thm:A}(2)), and~\eqref{eq:tripartite-bound},
\begin{align}
\phi_J\bigl(\vecop(\Tr_C(\ket{\psi_1}\bra{\psi_2}))\bigr)
&\le \phi_J(\ket{\psi_1}_{ABC})\, \phi_J(\ket{\overline{\psi_2}}_{A'B'C})
= \bigl(\phi_{I_1}(\ket{\psi_1})\, \phi_{I_2}(\ket{\overline{\psi_2}})\bigr)^{3/(2W)} \notag \\
&\le \bigl(\chi(\ket{\psi_1})\,\chi(\ket{\psi_2})\bigr)^{3/(2W)} \, 2^{(n_A + n_B + n_C) / W}. \label{eq:double-contraction-bound}
\end{align}

\paragraph{The controlled-swap state.}
The exact construction of~\cite{LZ26} uses a single control qubit. We use $h$ control qubits so that the spectral advantage grows exponentially in $h$ and absorbs the constant losses in our error estimates. Let $m, h \ge 1$ and $G \in \F_2^{m \times h}$. Split $A = A_0 A_1$ and $C = C_1 C_2$, where $A_0$ carries $h$ control qubits and $A_1, B, C_1, C_2$ carry $m$ data qubits each, so $(n_A, n_B, n_C) = (m + h, m, 2m)$ and $I_{AB} = I_{A_0 A_1 B}$. For $v \in \F_2^m$, write $|v|$ for its Hamming weight and set $S_v = \bigotimes_{\ell=1}^m \SWAP_{A_{1,\ell}, B_\ell}^{v_\ell}$. Start from the stabilizer state
\[
\ket{\Phi_0} := 2^{-m}\ket{+}_{A_0}^{\otimes h} \ket{E_{A_1 C_1}}^{\otimes m} \ket{E_{B C_2}}^{\otimes m} \in V_{m+h, m, 2m}.
\]
We apply the controlled swap $\sum_{z \in \F_2^h} \ketbra{z}{z}_{A_0} \otimes S_{Gz}$ to $\ket{\Phi_0}$ to prepare
\begin{equation}\label{eq:witness-G}
\ket{\Psi_G} := 2^{-m - h/2} \sum_{z \in \F_2^h} \sum_{x, y \in \F_2^m} \bigl(\ket{z}_{A_0} \otimes S_{Gz}(\ket{x}_{A_1}\ket{y}_B)\bigr) \ket{x, y}_C \in V_{m+h, m, 2m}.
\end{equation}

\begin{lemma}\label{lem:witness-spectral}
For every $G \in \F_2^{m \times h}$,
\begin{equation}\label{eq:ideal-contraction}
2^{2m+h} \Tr_C(\ketbra{\Psi_G}{\Psi_G}) = I_{AB} + \sum_{u \in \F_2^h \setminus \{0\}} X^u_{A_0} \otimes S_{Gu}.
\end{equation}
Moreover, setting $\kappa := 2(2 - \sqrt{3})/W$ (with $W = 1 + \sqrt{3}$), in every system $(\phi_J)_J \in \mathcal{F}$ we have
\begin{equation}\label{eq:phi-I-S}
\phi_J(\vecop(I_{AB})) = 2^{(4m + 2h)/W}, \qquad \phi_J\bigl(\vecop(I_{A_0} \otimes S_{Gu})\bigr) = \phi_J(\vecop(I_{AB})) \, 2^{-\kappa |Gu|}.
\end{equation}
\end{lemma}

\begin{proof}
We first trace out $C$ in~\eqref{eq:witness-G}. Substituting $u = z + z'$ and using $S_{Gz} S_{Gz'}^\dagger = S_{G(z+z')}$, we obtain
\[
2^{2m+h}\Tr_C(\ketbra{\Psi_G}{\Psi_G})
= \sum_{u \in \F_2^h} \Bigl(\sum_{z \in \F_2^h} \ketbra{z}{z+u}_{A_0}\Bigr) \otimes S_{Gu}
= \sum_{u \in \F_2^h} X^u_{A_0} \otimes S_{Gu}.
\]
Under vectorization, $\vecop(I_{AB}) = \ket{E_{AA'}}^{\otimes (m+h)} \otimes \ket{E_{BB'}}^{\otimes m}$ consists of $2m + h$ EPR pairs of length $2$, so $\phi_J(\vecop(I_{AB})) = 2^{(4m+2h)/W}$. In $\vecop(I_{A_0} \otimes S_{Gu})$, each of the $|Gu|$ coordinates with $(Gu)_\ell = 1$ replaces $\ket{E_{AA'}} \otimes \ket{E_{BB'}}$ (total length $4$) by $\vecop(\SWAP) = \ket{E_{AB'}} \otimes \ket{E_{BA'}}$ (total length $2\sqrt{3}$). Together, these $|Gu|$ replacements reduce the total length by $2(2 - \sqrt{3})|Gu| = W \kappa |Gu|$, which proves~\eqref{eq:phi-I-S}.
\end{proof}

Since $n_A + n_B + n_C = 4m + h$, the stabilizer factor $2^{(n_A + n_B + n_C)/W}$ in~\eqref{eq:double-contraction-bound} and $\phi_J(\vecop(I_{AB})) = 2^{(4m+2h)/W}$ have ratio
\begin{equation}\label{eq:surplus}
\frac{2^{(4m + h)/W}}{\phi_J(\vecop(I_{AB}))} = 2^{-h/W}.
\end{equation}
This factor $2^{-h/W}$ gives the advantage of $\ket{\Psi_G}$ over stabilizer states. If two states $\ket{\Psi_1}, \ket{\Psi_2}$ of stabilizer rank at most $r$ contract to an operator whose spectral value is within a constant factor of $\phi_J(\vecop(I_{AB}))$, then~\eqref{eq:double-contraction-bound} and~\eqref{eq:surplus} force $r$ to grow exponentially in $h$.

\subsection{Reduction to small error}\label{subsec:reduction}

An arbitrary $n$-qubit vector $\ket{v}$ in Theorem~\ref{thm:main} may have small $n$ and small fidelity $F_n(\ket{v})$. To pass to states on many qubits that are close to tensor powers of $\ket{T}$, we apply Clifford averaging to tensor powers $\ket{v}^{\otimes k}$ as $k \to \infty$.

Since $\braket{T}{ZT} = 0$, the states $\{Z^e \ket{T}^{\otimes N} : e \in \F_2^N\}$ form an orthonormal basis of $(\C^2)^{\otimes N}$. The single-qubit Clifford unitary $TXT^\dagger = (X + Y)/\sqrt{2}$ fixes $\ket{T}$ and sends $Z\ket{T}$ to $-Z\ket{T}$. Hence, for each $r \in \F_2^N$, the Clifford unitary $C_r := \bigotimes_{i=1}^N (TXT^\dagger)^{r_i}$ acts diagonally in this basis as
\begin{equation}\label{eq:Cr-action}
C_r Z^e \ket{T}^{\otimes N} = (-1)^{r \cdot e} Z^e \ket{T}^{\otimes N}.
\end{equation}
We use $C_r$ both in the averaging step below and to cancel error cross terms in Section~\ref{subsec:errors}.

In Section~\ref{subsec:errors}, we will prove the following lower bound for states close to $\ket{T}^{\otimes 8m}$, where the block size $8$ comes from the eight-qubit Reed--Muller code and the divisibility $16 \mid m$ corresponds to taking $h = m/16$ control qubits in $\ket{\Psi_G}$.

\begin{proposition}\label{prop:high-fid}
Under Theorem~\ref{thm:A}, there exist $\eta \in (0, 1)$ and an integer $m_0 \ge 1$ such that for every integer $m \ge m_0$ divisible by $16$, and every $8m$-qubit vector $\ket{\psi} = \sum_{e \in \F_2^{8m}} \alpha_e Z^e \ket{T}^{\otimes 8m}$ with $\alpha_0 = 1$ and $\sum_{e \neq 0} |\alpha_e|^2 \le \eta$,
\[
\log_2 \chi(\ket{\psi}) \ge \frac{m}{48} - 1.
\]
\end{proposition}

To pass from an arbitrary nonzero vector $\ket{v}$ to the hypotheses of Proposition~\ref{prop:high-fid}, we use a Clifford averaging argument due to Kalra and Sinha~\cite[Sec.~5]{KS26}. For completeness, we include the short proof.

\begin{lemma}[\cite{KS26}]\label{lem:clifford-avg}
For every integer $N \ge 1$, every $\eta \in (0, 1)$, and every nonzero $N$-qubit vector $\ket{v}$ with $f := F_N(\ket{v}) > 0$, there exists an $N$-qubit vector $\ket{\psi} = \sum_{e \in \F_2^N} \alpha_e Z^e \ket{T}^{\otimes N}$ satisfying $\alpha_0 = 1$, $\sum_{e \neq 0} |\alpha_e|^2 \le \eta$, and $\chi(\ket{\psi}) \le \lceil 1/(\eta f) \rceil\,\chi(\ket{v})$.
\end{lemma}

\begin{proof}
Since rescaling $\ket{v}$ leaves $\chi(\ket{v})$ and $F_N(\ket{v})$ unchanged, we may assume $\braket{T^{\otimes N}}{v} = 1$ and write $\ket{v} = \ket{T}^{\otimes N} + \ket{v_\perp}$ with $\braket{T^{\otimes N}}{v_\perp} = 0$ and $\norm{\ket{v_\perp}}_2^2 = f^{-1} - 1$. By~\eqref{eq:Cr-action}, $\E_{r \in \F_2^N}[C_r \ket{v_\perp}] = 0$. Set $L := \lceil 1/(\eta f) \rceil$, draw $r_1, \dots, r_L \in \F_2^N$ independently and uniformly, and define $\ket{\psi} := L^{-1} \sum_{i=1}^L C_{r_i} \ket{v}$. Then $\braket{T^{\otimes N}}{\psi} = 1$ for every choice of $r_1, \dots, r_L$, and by independence the cross terms cancel in expectation:
\[
\E\bigl[\norm{\ket{\psi} - \ket{T}^{\otimes N}}_2^2\bigr]
= \frac{1}{L^2} \sum_{i=1}^L \E\bigl[\norm{C_{r_i}\ket{v_\perp}}_2^2\bigr]
= \frac{f^{-1} - 1}{L} \le \eta.
\]
Choose a realization with $\norm{\ket{\psi} - \ket{T}^{\otimes N}}_2^2 \le \eta$. Then $\sum_{e \neq 0} |\alpha_e|^2 \le \eta$, and by Clifford invariance and subadditivity of $\chi$, we have $\chi(\ket{\psi}) \le L \chi(\ket{v})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:high-fid}]
Fix any integer $n \ge 1$ and any nonzero $n$-qubit vector $\ket{v}$, with $r = \chi(\ket{v})$ and $f = F_n(\ket{v})$. If $f = 0$ the bound is trivial, so assume $f > 0$. Let $\eta \in (0, 1)$ and $m_0 \ge 1$ be the constants from Proposition~\ref{prop:high-fid}. Let $k$ run through positive multiples of $128$ large enough that $nk/8 \ge m_0$, and set $N := nk$ and $m := N/8$, so that $16 \mid m$ and $m \ge m_0$. Since tensor products of stabilizer states are stabilizer states, $\chi(\ket{v}^{\otimes k}) \le r^k$. Fidelity is also multiplicative, so $F_N(\ket{v}^{\otimes k}) = f^k$. We apply Lemma~\ref{lem:clifford-avg} with this $\eta$ to $\ket{v}^{\otimes k}$ to obtain $\ket{\psi}$ satisfying the hypotheses of Proposition~\ref{prop:high-fid} with $\chi(\ket{\psi}) \le \lceil 1/(\eta f^k) \rceil\, r^k \le \bigl((1 + \eta^{-1})/f^k\bigr)\, r^k$. By Proposition~\ref{prop:high-fid},
\[
k \log_2\Bigl(\frac{r}{f}\Bigr) + \log_2(1 + \eta^{-1}) \ge \log_2 \chi(\ket{\psi}) \ge \frac{m}{48} - 1 = \frac{nk}{384} - 1.
\]
Dividing by $k$ and letting $k \to \infty$, we obtain $\log_2(r/f) \ge n/384$, i.e., $F_n(\ket{v}) \le \chi(\ket{v})\, 2^{-n/384}$.

Finally, if $\norm{\ket{v} - \ket{T}^{\otimes n}}_2 \le \delta < 1$, then $\ket{v} \neq 0$, and by orthogonal projection onto $\C\ket{v}$,
\[
1 - F_n(\ket{v}) = \min_{c \in \C} \norm{c\ket{v} - \ket{T}^{\otimes n}}_2^2 \le \norm{\ket{v} - \ket{T}^{\otimes n}}_2^2 \le \delta^2.
\]
Hence $F_n(\ket{v}) \ge 1 - \delta^2$ and $\chi(\ket{v}) \ge (1 - \delta^2)\, 2^{n/384}$. Minimizing over $\ket{v}$ proves $\chi_\delta(\ket{T}^{\otimes n}) \ge (1 - \delta^2)\, 2^{n/384}$.
\end{proof}

\subsection{Bounding the errors}\label{subsec:errors}

To prove Proposition~\ref{prop:high-fid}, we apply a linear map $L_G \colon (\C^2)^{\otimes 8m} \to V_{m+h, m, 2m}$, built on eight-qubit blocks from the first-order Reed--Muller code $\RM(1,3)$, to a vector $\ket{\psi} = \sum_e \alpha_e Z^e \ket{T}^{\otimes 8m}$ close to $\ket{T}^{\otimes 8m}$. On $\ket{T}^{\otimes 8m}$, $L_G$ prepares $\ket{\Psi_G}$, while each basis error $Z^e \ket{T}^{\otimes 8m}$ ($e \neq 0$) either vanishes or produces Pauli errors on $\ket{\Psi_G}$. Before contracting two copies, we apply independent random Clifford unitaries $C_r, C_{r'}$ from~\eqref{eq:Cr-action} and independent random qubit permutations $\Pi_\pi, \Pi_{\pi'}$: averaging over $r, r'$ cancels cross terms between distinct error pairs $(e, e')$, and the random permutations suppress high-weight combined syndromes.

We first state the action of $L_G \Pi_\pi$ on $\{Z^e \ket{T}^{\otimes 8m}\}$ (Proposition~\ref{prop:rm-prep}) and the permutation tail bound (Proposition~\ref{prop:perm-bounds}), proved in Appendices~\ref{app:rm} and~\ref{app:perm}.

Index the four single-qubit Pauli matrices by $j = (j_1, j_2) \in \F_2^2 \cong \F_4$ (as an additive group) via $P_{00} = I$, $P_{10} = Z$, $P_{01} = X$, $P_{11} = Y$. For $\nu = (\nu_1, \dots, \nu_m) \in \F_4^m$, write $P_\nu = \bigotimes_{\ell=1}^m P_{\nu_\ell}$ and $|\nu| = |\{\ell \in [m] : \nu_\ell \neq 0\}|$.

Index each eight-qubit block by $s = (s_0, s_1, s_2) \in \F_2^3$. For $e_0 \in \F_2^8$, define the syndrome
\[
j(e_0) := \Bigl(\sum_{s \in \F_2^3} e_{0,s} s_1,\; \sum_{s \in \F_2^3} e_{0,s} s_2\Bigr) \in \F_2^2 \cong \F_4.
\]
For $\pi \in S_{8m}$, let $\Pi_\pi$ be the unitary permuting the $8m$ qubits according to $\pi$, so that $\Pi_\pi Z^e \ket{T}^{\otimes 8m} = Z^{\pi(e)} \ket{T}^{\otimes 8m}$ for all $e \in \F_2^{8m}$. Partition $\pi(e)$ into $m$ consecutive blocks $\pi(e)^{(1)}, \dots, \pi(e)^{(m)} \in \F_2^8$. Let $\mathcal{E}(\pi) \subseteq \F_2^{8m}$ be the set of vectors $e$ for which every block $\pi(e)^{(\ell)}$ has even Hamming weight, and define
\[
j_\pi(e) := \bigl(j(\pi(e)^{(1)}), \dots, j(\pi(e)^{(m)})\bigr) \in \F_4^m.
\]

The map $L_G \Pi_\pi$ annihilates any input with an odd-weight block, and on inputs whose blocks all have even weight it produces $Z$ errors on $A_0$ paired with identical Pauli errors on $A_1$ and $B$.

\begin{proposition}[Proved in Appendix~\ref{app:rm}]\label{prop:rm-prep}
For every $m, h \ge 1$ and $G \in \F_2^{m \times h}$, there is a linear map $L_G \colon (\C^2)^{\otimes 8m} \to V_{m+h, m, 2m}$, realized up to a fixed nonzero scalar by stabilizer operations with postselection, together with functions $q_\pi \colon \mathcal{E}(\pi) \to \F_2^h$ and $\sigma_\pi \colon \mathcal{E}(\pi) \to \{\pm 1\}$ (with $q_\pi(0) = 0$ and $\sigma_\pi(0) = 1$) such that for every $\pi \in S_{8m}$ and every $e \in \F_2^{8m}$,
\begin{equation}\label{eq:L-G-action}
L_G \Pi_\pi \bigl(Z^e \ket{T}^{\otimes 8m}\bigr) =
\begin{cases}
0 & \text{if } e \notin \mathcal{E}(\pi), \\[3pt]
\sigma_\pi(e)\,\bigl(Z^{q_\pi(e)}_{A_0} \otimes P_{j_\pi(e), A_1} \otimes P_{j_\pi(e), B} \otimes I_C\bigr) \ket{\Psi_G} & \text{if } e \in \mathcal{E}(\pi).
\end{cases}
\end{equation}
Moreover, $\chi(L_G \Pi_\pi \ket{y}) \le \chi(\ket{y})$ for every $8m$-qubit vector $\ket{y}$.
\end{proposition}

To control the resulting Pauli errors after contracting two copies, we also bound the probability that two independent random permutations produce a combined syndrome of large weight. For $\theta \in [0, 1/2]$, define
\[
g(\theta) := H_2(\theta) - \theta \log_2(3/2),
\]
where $H_2(\theta) = -\theta \log_2 \theta - (1-\theta)\log_2(1-\theta)$.

\begin{proposition}[Proved in Appendix~\ref{app:perm}]\label{prop:perm-bounds}
For every $m \ge 1$, let $\pi, \pi' \in S_{8m}$ be independent uniformly random permutations. For every pair $e, e' \in \F_2^{8m}$ and every $\tau \in (0, 2/5]$ with $g(\tau) \le \log_2(8/5)$,
\[
\Pr_{\pi, \pi'}\bigl[e \in \mathcal{E}(\pi),\; e' \in \mathcal{E}(\pi'),\; |j_\pi(e) + j_{\pi'}(e')| > \tau m\bigr] \le (m + 1)^2 (8m + 1)^2 \, 2^{-m g(\tau)}.
\]
\end{proposition}

The contraction of two independently randomized copies expands in the orthogonal family $\{\Omega_{u,\lambda,\nu}\}$ defined below. We keep all terms with $u = 0$ and split those with $u \neq 0$ at Pauli weight $\tau m$. For a suitable $G$, the low-weight sum has exponentially small spectral value relative to $\phi_J(\vecop(I_{AB}))$, while Clifford averaging and Proposition~\ref{prop:perm-bounds} bound the high-weight sum in Frobenius norm in expectation.

Observe first that $(P \otimes P)\SWAP = \SWAP(P \otimes P)$ for any single-qubit operator $P$, and hence $[P_\nu \otimes P_\nu, S_v] = 0$ for all $\nu \in \F_4^m$ and $v \in \F_2^m$. For any $G \in \F_2^{m \times h}$ and $(u, \lambda, \nu) \in \F_2^h \times \F_2^h \times \F_4^m$, define the unitary operator on $A_0 A_1 B$
\[
\Omega_{u, \lambda, \nu} := Z^{\lambda}_{A_0} X^u_{A_0} \otimes \bigl(P_{\nu, A_1} \otimes P_{\nu, B}\bigr) S_{Gu},
\]
so that $\Omega_{0,0,0} = I_{AB}$.

For $\tau \in (0, 3/4]$, let $\mathcal{B}_\tau := \{\nu \in \F_4^m : |\nu| \le \tau m\}$, with cardinality $K := |\mathcal{B}_\tau| = \sum_{i=0}^{\lfloor \tau m \rfloor} \binom{m}{i} 3^i$, and set $h_3(\tau) := H_2(\tau) + \tau \log_2 3$. Setting $x = \frac{\tau}{3(1-\tau)} \in (0, 1]$, we obtain
\begin{equation}\label{eq:K-bound}
K \le x^{-\tau m} \sum_{i=0}^m \binom{m}{i} (3x)^i = x^{-\tau m} (1 + 3x)^m = 2^{m h_3(\tau)}.
\end{equation}
With $\kappa = 2(2 - \sqrt{3})/W$ as in Lemma~\ref{lem:witness-spectral}, set $\rho := 1 - \log_2(1 + 2^{-\kappa})$.

To bound a sum of $K$ paired Pauli errors on $A$ and $B$, we also need the spectral value of a $K$-dimensional maximally entangled state. For distinct parties $x, y$ and an integer $K \ge 1$, let $\ket{E_{xy}^{(K)}} = \sum_{i=1}^K \ket{i}_x \ket{i}_y$ (with $\C^1$ on the remaining parties). For any spectral point $\phi$, the $q$-th power $(\ket{E_{xy}^{(K)}})^{\otimes q} = \ket{E_{xy}^{(K^q)}}$ is a restriction of $\ket{E_{xy}}^{\otimes \lceil q \log_2 K \rceil}$, and $\ket{E_{xy}}^{\otimes \lfloor q \log_2 K \rfloor}$ is a restriction of $\ket{E_{xy}^{(K^q)}}$. Taking $q$-th roots as $q \to \infty$, we obtain
\begin{equation}\label{eq:edge-K}
\phi\bigl(\ket{E_{xy}^{(K)}}\bigr) = K^{d_\phi(x, y)} \qquad (K \ge 1).
\end{equation}

We first choose $G$ to bound the spectral value of the low-weight swap terms ($u \neq 0$, $|\nu| \le \tau m$).

\begin{lemma}\label{lem:sparse-cost}
For every $m, h \ge 1$ and $\tau \in (0, 3/4]$, there exists a matrix $G \in \F_2^{m \times h}$ with the following property: for arbitrary complex coefficients $c_{u, \lambda, \nu}$, the operator
\[
R := \sum_{u \in \F_2^h \setminus \{0\}} \sum_{\lambda \in \F_2^h} \sum_{\nu \in \mathcal{B}_\tau} c_{u, \lambda, \nu}\, \Omega_{u, \lambda, \nu}
\]
satisfies, in every system $(\phi_J)_J \in \mathcal{F}$,
\begin{equation}\label{eq:sparse-spectral}
\phi_J(\vecop(R)) \le 2^{-m \Delta_2}\, \phi_J(\vecop(I_{AB})),
\end{equation}
where $\Delta_2 := \rho - h_3(\tau)/W - h/m$.
\end{lemma}

\begin{proof}
For a uniformly random $G \in \F_2^{m \times h}$ and fixed $u \in \F_2^h \setminus \{0\}$, the vector $Gu$ is uniform in $\F_2^m$, so $\E_G[2^{-\kappa |Gu|}] = \bigl((1 + 2^{-\kappa})/2\bigr)^m = 2^{-m\rho}$. Summing over all $2^h - 1 < 2^h$ nonzero $u$, we choose a matrix $G$ for which the sum is at most its expectation:
\begin{equation}\label{eq:good-G}
\sum_{u \in \F_2^h \setminus \{0\}} 2^{-\kappa |Gu|} \le 2^{h - m\rho}.
\end{equation}

Now fix $u \in \F_2^h \setminus \{0\}$. For each $\nu \in \mathcal{B}_\tau$, set $T_{u, \nu} := \sum_{\lambda \in \F_2^h} c_{u, \lambda, \nu} Z^{\lambda}_{A_0} X^u_{A_0}$ on $\mathcal{H}_{A_0}$, so the $u$-summand of $R$ is
\[
R_u = \sum_{\nu \in \mathcal{B}_\tau} \bigl(T_{u, \nu} \otimes P_{\nu, A_1} \otimes P_{\nu, B}\bigr)\bigl(I_{A_0} \otimes S_{Gu}\bigr).
\]
By~\eqref{eq:vec-rules}, left multiplication acts only on parties $A$ and $B$:
\[
\vecop(R_u) = \sum_{\nu \in \mathcal{B}_\tau} \Bigl((T_{u, \nu} \otimes P_{\nu})_A \otimes (P_{\nu})_B \otimes I_{A'} \otimes I_{B'}\Bigr)\,\vecop(I_{A_0} \otimes S_{Gu}).
\]
Define local linear maps $L_A \colon \C^K \otimes \mathcal{H}_A \to \mathcal{H}_A$ and $L_B \colon \C^K \otimes \mathcal{H}_B \to \mathcal{H}_B$ by $L_A(\ket{\nu} \otimes \ket{\xi}) = (T_{u, \nu} \otimes P_{\nu})\ket{\xi}$ and $L_B(\ket{\nu} \otimes \ket{\eta}) = P_{\nu}\ket{\eta}$. Then $\vecop(R_u)$ is a restriction of $\ket{E_{AB}^{(K)}} \otimes \vecop(I_{A_0} \otimes S_{Gu})$:
\[
\vecop(R_u) = (L_A \otimes L_B \otimes I_{A'} \otimes I_{B'})\Bigl(\ket{E_{AB}^{(K)}} \otimes \vecop(I_{A_0} \otimes S_{Gu})\Bigr).
\]
Since $\norm{A - B}_2 = 1$, by monotonicity, multiplicativity, \eqref{eq:edge-K}, and~\eqref{eq:phi-I-S},
\[
\phi_J(\vecop(R_u))
\le K^{1/W}\, \phi_J\bigl(\vecop(I_{A_0} \otimes S_{Gu})\bigr)
= K^{1/W}\, 2^{-\kappa |Gu|}\, \phi_J(\vecop(I_{AB})).
\]
Summing over $u \in \F_2^h \setminus \{0\}$ by subadditivity and using~\eqref{eq:K-bound} and~\eqref{eq:good-G}, we obtain~\eqref{eq:sparse-spectral}.
\end{proof}

We next apply random Clifford unitaries $C_r$ and permutations $\pi$ to keep the remaining operator close to $I_{AB}$ in Frobenius norm.

\begin{lemma}\label{lem:double-copy}
Let $m, h \ge 1$, $G \in \F_2^{m \times h}$, $\eta \in (0, 1)$, and $\tau \in (0, 2/5]$ with $g(\tau) \le \log_2(8/5)$, and set $\Delta_1 := g(\tau) - h/m$. For every $8m$-qubit vector $\ket{\psi} = \sum_{e \in \F_2^{8m}} \alpha_e Z^e \ket{T}^{\otimes 8m}$ with $\alpha_0 = 1$ and $\sum_{e \neq 0} |\alpha_e|^2 \le \eta$, there exist vectors $\ket{\Psi_1}, \ket{\Psi_2} \in V_{m+h, m, 2m}$ of stabilizer rank at most $\chi(\ket{\psi})$ such that $M := 2^{2m+h}\Tr_C(\ket{\Psi_1}\bra{\Psi_2})$ decomposes as $M = U + R$ with the following properties.
\begin{enumerate}
\item $R$ is a linear combination of $\{\Omega_{u, \lambda, \nu} : u \in \F_2^h \setminus \{0\},\; \lambda \in \F_2^h,\; \nu \in \mathcal{B}_\tau\}$;
\item the remaining operator $U$ satisfies
\begin{equation}\label{eq:frob-bound}
\frac{\norm{U - I_{AB}}_F^2}{\norm{I_{AB}}_F^2} \le (1 + \eta)^2 - 1 + (1 + \eta)^2 (m + 1)^2 (8m + 1)^2\, 2^{-m \Delta_1}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $(\pi, r) \in S_{8m} \times \F_2^{8m}$, define $\ket{\Psi(\pi, r)} := L_G \Pi_\pi C_r \ket{\psi} \in V_{m+h, m, 2m}$, where $C_r$ is defined in~\eqref{eq:Cr-action} and $L_G$ is the map from Proposition~\ref{prop:rm-prep}. Then $\chi(\ket{\Psi(\pi, r)}) \le \chi(C_r \ket{\psi}) = \chi(\ket{\psi})$ and
\[
\ket{\Psi(\pi, r)} = \sum_{e \in \mathcal{E}(\pi)} (-1)^{r \cdot e} \sigma_\pi(e) \alpha_e \, \bigl(Z^{q_\pi(e)}_{A_0} \otimes P_{j_\pi(e), A_1} \otimes P_{j_\pi(e), B} \otimes I_C\bigr) \ket{\Psi_G}.
\]

Draw $(\pi, r)$ and $(\pi', r')$ independently and uniformly from $S_{8m} \times \F_2^{8m}$, and set
\[
M := 2^{2m+h}\Tr_C\bigl(\ket{\Psi(\pi, r)}\bra{\Psi(\pi', r')}\bigr).
\]
By~\eqref{eq:ideal-contraction} and Hermiticity of the Pauli operators, each pair $(e, e') \in \mathcal{E}(\pi) \times \mathcal{E}(\pi')$ contributes terms with Pauli errors on the left and right of $X^u_{A_0} \otimes S_{Gu}$. For any $q, q' \in \F_2^h$ and $j, j' \in \F_4^m$, we have $[P_{j'} \otimes P_{j'}, S_{Gu}] = 0$, $Z^q X^u Z^{q'} = (-1)^{u \cdot q'} Z^{q+q'} X^u$, and $(P_j \otimes P_j)(P_{j'} \otimes P_{j'}) = \pm\, P_{j+j'} \otimes P_{j+j'}$ (since the single-qubit Pauli product phase in $\{\pm 1, \pm i\}$ squares to $\pm 1$). Hence all error factors move to the left of $X^u_{A_0} \otimes S_{Gu}$:
\[
\bigl(Z^q_{A_0} \otimes P_{j, A_1} \otimes P_{j, B}\bigr)\bigl(X^u_{A_0} \otimes S_{Gu}\bigr)\bigl(Z^{q'}_{A_0} \otimes P_{j', A_1} \otimes P_{j', B}\bigr) = \pm\, \Omega_{u,\, q + q',\, j + j'}.
\]
Expanding the trace, we obtain $M = \sum_{u, \lambda, \nu} c_{u, \lambda, \nu}\, \Omega_{u, \lambda, \nu}$, where
\[
c_{u, \lambda, \nu} = \sum_{\substack{e \in \mathcal{E}(\pi),\; e' \in \mathcal{E}(\pi') \\ q_\pi(e) + q_{\pi'}(e') = \lambda,\; j_\pi(e) + j_{\pi'}(e') = \nu}} (-1)^{r \cdot e + r' \cdot e'} \hat{\sigma}_u(\pi, e; \pi', e') \, \alpha_e \overline{\alpha_{e'}}
\]
for signs $\hat{\sigma}_u \in \{\pm 1\}$ with $\hat{\sigma}_0(\pi, 0; \pi', 0) = 1$. In particular, the $(e, e') = (0, 0)$ summand always contributes $|\alpha_0|^2 = 1$ to $c_{0,0,0}$.

We next check that the operators $\{\Omega_{u, \lambda, \nu}\}$ are pairwise orthogonal in the Hilbert--Schmidt inner product, each with norm $\norm{I_{AB}}_F = 2^{m + h/2}$. Indeed, by $[P_\nu \otimes P_\nu, S_{Gu}] = 0$, cyclicity of trace, and $S_{Gu}^2 = I$,
\begin{align*}
\Tr\bigl(\Omega_{u, \lambda, \nu}^\dagger \Omega_{u', \lambda', \nu'}\bigr)
&= \Tr\bigl(X^u Z^{\lambda + \lambda'} X^{u'}\bigr)\, \Tr\bigl(S_{Gu}(P_{\nu} \otimes P_{\nu})(P_{\nu'} \otimes P_{\nu'}) S_{Gu'}\bigr) \\
&= 2^h \one_{u = u'} \one_{\lambda = \lambda'} \cdot \bigl(\Tr(P_{\nu} P_{\nu'})\bigr)^2
= 2^{2m + h} \one_{(u, \lambda, \nu) = (u', \lambda', \nu')}.
\end{align*}
Let $R$ be the sum of all terms in $M$ with $u \neq 0$ and $|\nu| \le \tau m$, and set $U := M - R$. When we subtract $I_{AB} = \Omega_{0,0,0}$, the $(0, 0)$ summand cancels from $c_{0,0,0}$. By orthogonality,
\[
\frac{\norm{U - I_{AB}}_F^2}{\norm{I_{AB}}_F^2}
= |c_{0,0,0} - 1|^2 + \sum_{(\lambda, \nu) \neq (0, 0)} |c_{0, \lambda, \nu}|^2 + \sum_{u \neq 0,\, \lambda,\, |\nu| > \tau m} |c_{u, \lambda, \nu}|^2.
\]
Since independent uniform $r, r' \in \F_2^{8m}$ satisfy $\E_{r,r'}[(-1)^{r \cdot (e_1 + e_2) + r' \cdot (e_1' + e_2')}] = \one_{e_1 = e_2}\one_{e_1' = e_2'}$, all cross terms between distinct pairs $(e, e')$ vanish upon averaging over $r, r'$. Moreover, for each fixed $u \in \F_2^h$, every surviving pair $(e, e')$ contributes to a unique $(\lambda, \nu)$. For $u = 0$ the $(0, 0)$ term cancels with $I_{AB}$, while each of the $2^h - 1$ nonzero values of $u$ contributes the same sum over high-weight pairs to the expectation, so
\[
\E_{r, r'}\left[\frac{\norm{U - I_{AB}}_F^2}{\norm{I_{AB}}_F^2}\right]
= \sum_{\substack{(e, e') \neq (0, 0) \\ e \in \mathcal{E}(\pi),\, e' \in \mathcal{E}(\pi')}} |\alpha_e|^2 |\alpha_{e'}|^2
+ (2^h - 1) \sum_{\substack{e \in \mathcal{E}(\pi),\; e' \in \mathcal{E}(\pi') \\ |j_\pi(e) + j_{\pi'}(e')| > \tau m}} |\alpha_e|^2 |\alpha_{e'}|^2.
\]
Since $\sum_e |\alpha_e|^2 \le 1 + \eta$, the first sum is at most $(1 + \eta)^2 - 1$, and $\sum_{e, e'} |\alpha_e|^2 |\alpha_{e'}|^2 \le (1 + \eta)^2$. Averaging over independent $\pi, \pi' \in S_{8m}$ and applying Proposition~\ref{prop:perm-bounds} (with $2^h - 1 < 2^h$), we obtain
\[
\E\left[\frac{\norm{U - I_{AB}}_F^2}{\norm{I_{AB}}_F^2}\right]
\le (1 + \eta)^2 - 1 + (1 + \eta)^2 (m + 1)^2 (8m + 1)^2\, 2^{-m \Delta_1}.
\]
Choose a realization $(\pi, r, \pi', r')$ for which $\norm{U - I_{AB}}_F^2$ is at most its expectation, and set $\ket{\Psi_1} = \ket{\Psi(\pi, r)}$ and $\ket{\Psi_2} = \ket{\Psi(\pi', r')}$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:high-fid}]
Set $\tau = 1/120 \in (0, 2/5]$ and $h/m = 1/16$. At $W = 1 + \sqrt{3}$, direct calculation gives $g(\tau) \approx 0.0647 < \log_2(8/5)$, $h_3(\tau) \approx 0.0827$, and $\rho \approx 0.0947$, so both exponents $\Delta_1 = g(\tau) - 1/16 \approx 0.0022$ and $\Delta_2 = \rho - h_3(\tau)/W - 1/16 \approx 0.0020$ are positive. Choose $\eta = 1/16$, so $(1 + \eta)^2 - 1 = 33/256 < 1/4$. Since $\Delta_1, \Delta_2 > 0$, we may choose $m_0 \ge 16$ large enough that for all $m \ge m_0$, we have $2^{-m \Delta_2} \le 1/4$ and the right-hand side of~\eqref{eq:frob-bound} is strictly less than $1/4$.

Now let $m \ge m_0$ be divisible by $16$, set $h = m/16$, and let $\ket{\psi}$ satisfy the hypotheses of Proposition~\ref{prop:high-fid}. Take a matrix $G \in \F_2^{m \times h}$ from Lemma~\ref{lem:sparse-cost}, and apply Lemma~\ref{lem:double-copy} with this $G$ and $\eta$ to obtain $\ket{\Psi_1}, \ket{\Psi_2}$ and $M = U + R$. Then by Lemma~\ref{lem:sparse-cost} and~\eqref{eq:frob-bound}, we have $\phi_J(\vecop(R)) \le \frac{1}{4}\phi_J(\vecop(I_{AB}))$ in every system $(\phi_J)_J \in \mathcal{F}$ and $\norm{U - I_{AB}}_F^2 < \frac{1}{4}\norm{I_{AB}}_F^2$.

Hence $U \neq 0$. Because $\vecop$ preserves inner products, setting $c = 1$ in $\min_{c \in \C} \norm{cU - I_{AB}}_F^2 = \bigl(1 - \gamma(\vecop(U), \vecop(I_{AB}))^2\bigr)\norm{I_{AB}}_F^2$, we obtain $\gamma(\vecop(U), \vecop(I_{AB}))^2 > 3/4$.

Now fix any system $(\phi_J)_J \in \mathcal{F}$. Since $U = M - R$, by subadditivity, scale invariance, \eqref{eq:double-contraction-bound}, \eqref{eq:surplus}, and Lemma~\ref{lem:sparse-cost},
\[
\phi_J(\vecop(U)) \le \phi_J(\vecop(M)) + \phi_J(\vecop(R)) \le \Bigl(\chi(\ket{\psi})^{3/W}\, 2^{-h/W} + \frac{1}{4}\Bigr) \phi_J(\vecop(I_{AB})).
\]
On the other hand, by Theorem~\ref{thm:A} applied to $\vecop(U)$ and $\vecop(I_{AB})$,
\[
\frac{3}{4}\,\phi_J(\vecop(I_{AB})) \le \sup_{(\phi_J)_J \in \mathcal{F}} \phi_J(\vecop(U)).
\]
Combining the two bounds and dividing by $\phi_J(\vecop(I_{AB})) > 0$, we obtain $\chi(\ket{\psi})^{3/W} \ge \frac{1}{2}\, 2^{h/W} = 2^{(h - W)/W}$, and hence
\[
\log_2 \chi(\ket{\psi}) \ge \frac{h - W}{3} = \frac{m}{48} - \frac{1 + \sqrt{3}}{3} > \frac{m}{48} - 1. \qedhere
\]
\end{proof}

\section*{Acknowledgments}

We sincerely thank Zhengyi Han, Yiming Li, Zimu Li, Zi-Wen Liu, and Fuchuan Wei for many helpful discussions, as well as for carefully revising the manuscript and offering valuable suggestions that greatly improved the paper.

\appendix

\section{Controlled swaps from Reed--Muller codes}\label{app:rm}

To prove Proposition~\ref{prop:rm-prep}, we first analyze a single eight-qubit block~\cite{CH17}. Because every codeword of $\RM(1,3)$ has Hamming weight divisible by $4$, projecting $Z^{e_0}\ket{T}^{\otimes 8}$ onto $\RM(1,3)$ reduces the phases $e^{i\frac{\pi}{4}|x|}$ to signs in $\{\pm 1\}$. We then postselect the decoded parity bit onto $\ket{+}$. This step annihilates odd-weight errors and leaves a $\CCZ$ state up to $Z$ errors when $|e_0|$ is even. Finally, we inject this resource state to implement $\CSWAP$ with paired Pauli errors.

Index eight qubits by $s = (s_0, s_1, s_2) \in \F_2^3$, and consider the first-order Reed--Muller code
\[
\mathcal{C} = \RM(1,3) = \bigl\{(d + s^\top v)_{s \in \F_2^3} : d \in \F_2,\; v \in \F_2^3\bigr\} \subset \F_2^8.
\]
For $e_0 \in \F_2^8$, let $|e_0|$ be its Hamming weight and define
\[
q(e_0) = \bigl(q_0(e_0), q_1(e_0), q_2(e_0)\bigr) := \sum_{s \in \F_2^3} e_{0,s} s \in \F_2^3,
\]
so that $j(e_0) = (q_1(e_0), q_2(e_0)) \in \F_4$ is the syndrome from Section~\ref{subsec:errors}.

\begin{lemma}\label{lem:single-block}
There is a linear map $\Lambda \colon (\C^2)^{\otimes 8} \otimes (\C^2)^{\otimes 3} \to (\C^2)^{\otimes 3}$, realized up to a fixed nonzero scalar by stabilizer operations with postselection, such that for every $e_0 \in \F_2^8$ and every three-qubit state $\ket{\xi}$ on $(A_0, A_1, B)$,
\[
\Lambda\bigl(Z^{e_0} \ket{T}^{\otimes 8} \otimes \ket{\xi}\bigr) =
\begin{cases}
0 & \text{if } |e_0| \text{ is odd}, \\[4pt]
\sigma(e_0)\,\bigl(Z^{q_0(e_0)}_{A_0} \otimes P_{j(e_0), A_1} \otimes P_{j(e_0), B}\bigr) \CSWAP_{A_0; A_1, B} \ket{\xi} & \text{if } |e_0| \text{ is even},
\end{cases}
\]
where $\sigma(e_0) = (-1)^{q_0(e_0) + q_1(e_0) + q_2(e_0) + q_1(e_0)q_2(e_0)} \in \{\pm 1\}$.
\end{lemma}

\begin{proof}
We first convert $Z^{e_0}\ket{T}^{\otimes 8}$ into $(-1)^{|q(e_0)|} Z^{q(e_0)}\ket{\CCZ}$ when $|e_0|$ is even, and into $0$ when $|e_0|$ is odd. Expand
\[
Z^{e_0}\ket{T}^{\otimes 8} = 2^{-4} \sum_{x \in \F_2^8} (-1)^{e_0 \cdot x} e^{i\frac{\pi}{4}|x|} \ket{x}.
\]
Project the eight-qubit register onto the stabilizer subspace $\operatorname{span}\{\ket{x} : x \in \mathcal{C}\}$, which is defined by four $Z$-type stabilizer generators. Apply the Clifford CNOT circuit mapping $\ket{(d + s^\top v)_s}$ to $\ket{d}\ket{v}\ket{0}^{\otimes 4}$, discard the four $\ket{0}$ qubits, and project qubit $d$ onto $\ket{+}$. Every codeword $x = (d + s^\top v)_s$ has weight $0$ (if $v=0, d=0$), weight $8$ (if $v=0, d=1$), or weight $4$ (if $v \neq 0$), so $e^{i\frac{\pi}{4}|x|} = (-1)^{\one_{v \neq 0}}$. Since $e_0 \cdot x = d|e_0| + v^\top q(e_0) \pmod 2$, the postselected three-qubit state (rescaled by $2^2$) is
\[
\frac{1}{2\sqrt{2}} \sum_{v \in \F_2^3} \Bigl(\frac{1 + (-1)^{|e_0|}}{2}\Bigr) (-1)^{v^\top q(e_0)} (-1)^{\one_{v \neq 0}} \ket{v}.
\]
If $|e_0|$ is odd, this state vanishes identically. If $|e_0|$ is even, apply the Clifford unitary $-X^{\otimes 3}$, which sends $\ket{v}$ to $-\ket{w}$ where $w = v + 1^3$ (with $1^3 = (1,1,1) \in \F_2^3$). Since $(-1)^{\one_{v \neq 0}} = (-1)^{\one_{w \neq 1^3}} = -(-1)^{w_0 w_1 w_2}$ and $(-1)^{v^\top q(e_0)} = (-1)^{|q(e_0)| + w^\top q(e_0)}$, the minus signs cancel and we obtain
\[
(-1)^{|q(e_0)|} Z^{q(e_0)} \ket{\CCZ}, \qquad \ket{\CCZ} = \frac{1}{2\sqrt{2}} \sum_{w \in \F_2^3} (-1)^{w_0 w_1 w_2} \ket{w}.
\]

We next use this resource state to implement the $\CCZ$ gate in the identity
\[
\CSWAP_{A_0; A_1, B} = \CNOT_{B \to A_1} H_B \, \CCZ_{A_0, A_1, B} \, H_B \CNOT_{B \to A_1}.
\]
Write $q_i := q_i(e_0)$. Given a three-qubit state on $(A_0, A_1, B)$, apply bitwise CNOTs from $(A_0, A_1, B)$ to $(-1)^{|q(e_0)|} Z^{q(e_0)} \ket{\CCZ}$, project the resource register onto $\ket{000}$, discard it, and rescale by $2^{3/2}$. This operation multiplies each basis state $\ket{w}$ ($w \in \F_2^3$) by $(-1)^{|q(e_0)| + w^\top q(e_0) + w_0 w_1 w_2}$ and therefore implements $(-1)^{|q(e_0)|}(Z^{q_0}_{A_0} \otimes Z^{q_1}_{A_1} \otimes Z^{q_2}_B)\CCZ$. Now apply this injection to $H_B \CNOT_{B \to A_1}\ket{\xi}$ and follow with $\CNOT_{B \to A_1} H_B$. We obtain $\CSWAP_{A_0; A_1, B}\ket{\xi}$ multiplied on the left by the conjugated Pauli factor. Since $\CNOT_{B \to A_1} H_B$ sends $Z_{A_1}$ to $Z_{A_1} Z_B$ and $Z_B$ (via $X_B$) to $X_{A_1} X_B$, this Pauli factor equals
\[
(-1)^{|q(e_0)|} Z^{q_0}_{A_0} \otimes (Z^{q_1}_{A_1} X^{q_2}_{A_1}) \otimes (Z^{q_1}_B X^{q_2}_B)
= (-1)^{q_0 + q_1 + q_2 + q_1 q_2} Z^{q_0}_{A_0} \otimes P_{j(e_0), A_1} \otimes P_{j(e_0), B},
\]
because $(ZX) \otimes (ZX) = (iY) \otimes (iY) = -Y \otimes Y$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rm-prep}]
Start with the stabilizer state $\ket{\Phi_0} \in V_{m+h, m, 2m}$ from Section~\ref{subsec:spectral}, and let $g_1^\top, \dots, g_m^\top \in \F_2^h$ be the rows of $G$. For each $\ell = 1, \dots, m$, prepare a fresh ancilla qubit $a_\ell$ in $\ket{0}$, apply CNOTs from the qubits of $A_0$ in the support of $g_\ell$ to $a_\ell$ (sending $\ket{z}_{A_0}\ket{0}_{a_\ell}$ to $\ket{z}_{A_0}\ket{g_\ell^\top z}_{a_\ell}$), and apply $\Lambda$ from Lemma~\ref{lem:single-block} to the $\ell$-th eight-qubit input block and $(a_\ell, A_{1,\ell}, B_\ell)$. Then uncompute $a_\ell$ via the same CNOTs from $A_0$, project $a_\ell$ onto $\ket{0}$, and discard it. Let $L_G \colon (\C^2)^{\otimes 8m} \to V_{m+h, m, 2m}$ be the resulting linear map.

On a basis input $\Pi_\pi(Z^e \ket{T}^{\otimes 8m}) = Z^{\pi(e)} \ket{T}^{\otimes 8m}$, if any block $\pi(e)^{(\ell)}$ has odd weight then $\Lambda$ maps the input to zero. Otherwise $e \in \mathcal{E}(\pi)$. Write $q_{0,\ell} := q_0(\pi(e)^{(\ell)})$. On $\ket{z}_{A_0}\ket{g_\ell^\top z}_{a_\ell}$, the operator $Z^{q_{0,\ell}}_{a_\ell}$ contributes a phase $(-1)^{q_{0,\ell} g_\ell^\top z}$. When we uncompute $a_\ell$, the ancilla returns to $\ket{0}$ (so the $\ket{0}$-projection acts trivially), and this phase acts as $Z^{q_{0,\ell} g_\ell}_{A_0}$ on $A_0$. Across $\ell = 1, \dots, m$, the operators act on disjoint pairs $(A_{1,\ell}, B_\ell)$ and commute on $A_0$, so the paired Paulis assemble into $P_{j_\pi(e), A_1} \otimes P_{j_\pi(e), B}$. We set
\[
q_\pi(e) := \sum_{\ell=1}^m q_{0,\ell} g_\ell \in \F_2^h, \qquad \sigma_\pi(e) := \prod_{\ell=1}^m \sigma(\pi(e)^{(\ell)}) \in \{\pm 1\}
\]
to obtain~\eqref{eq:L-G-action}. Finally, up to a fixed nonzero scalar, $L_G \Pi_\pi$ is a composition of preparations of stabilizer ancillas, Clifford unitaries, and Pauli projections with postselection (discarding the measured ancillas), each of which sends every stabilizer state to a scalar multiple of a stabilizer state or to zero~\cite{AG04}. Hence $\chi(L_G \Pi_\pi \ket{y}) \le \chi(\ket{y})$.
\end{proof}

\section{Tail bound for random permutations}\label{app:perm}

To prove Proposition~\ref{prop:perm-bounds}, we first bound the distribution of $|j_\pi(e)|$ for a single random permutation using MacWilliams weight enumerators, and then combine two independent copies. Extend $g(\theta)$ from Section~\ref{subsec:errors} to the piecewise function $\tilde{g} \colon [0, 1] \to \R$ defined by
\[
\tilde{g}(\theta) :=
\begin{cases}
H_2(\theta) - \theta \log_2(3/2), & 0 \le \theta \le \tfrac{1}{2}, \\[3pt]
2 - H_2(\theta) - \theta \log_2(3/2), & \tfrac{1}{2} < \theta \le 1.
\end{cases}
\]

\begin{proof}[Proof of Proposition~\ref{prop:perm-bounds}]
We first prove the bound for a single permutation: for every $e \in \F_2^{8m}$ and every integer $0 \le d \le m$,
\begin{equation}\label{eq:single-copy-perm}
\Pr_\pi\bigl[e \in \mathcal{E}(\pi) \text{ and } |j_\pi(e)| = d\bigr] \le (8m + 1)\, 2^{-m \tilde{g}(d/m)}.
\end{equation}
If $w = |e| \in \{0, 8m\}$, then every eight-qubit block has weight $0$ or $8$, so $j_\pi(e) = 0$ for every $\pi$ (since $\sum_{s \in \F_2^3} s = 0$) and~\eqref{eq:single-copy-perm} is trivial because $\tilde{g}(0) = 0$. Assume $1 \le w \le 8m - 1$ and set $\alpha = w/(8m) \in (0, 1)$.

On a single eight-qubit block, a vector $e_0 \in \F_2^8$ has even weight and $j(e_0) = (0,0)$ if and only if $e_0$ is orthogonal to the three-dimensional subspace $V_0 = \operatorname{span}\{1^8, (s_1)_s, (s_2)_s\} \subset \F_2^8$ (where $1^8$ is the all-ones vector), whose eight vectors are $0$, $1^8$, and six vectors of weight~$4$. Let $A(x)$ and $B(x)$ be the weight enumerators of vectors of even weight in $\F_2^8$ with $j(e_0) = 0$ and $j(e_0) \neq 0$, respectively. By the MacWilliams identity~\cite{Mac63} $|V_0|^{-1} \sum_{c \in V_0} (1+x)^{8-|c|}(1-x)^{|c|}$ applied to $V_0^\perp$ and the weight enumerator of all even-weight vectors in $\F_2^8$, we have
\begin{align*}
A(x) &= \frac{1}{8}\Bigl((1+x)^8 + (1-x)^8 + 6(1+x)^4(1-x)^4\Bigr), \\
A(x) + B(x) &= \frac{1}{2}\Bigl((1+x)^8 + (1-x)^8\Bigr).
\end{align*}
Subtracting the two equations, we obtain
\[
B(x) = \frac{3}{8}\Bigl((1+x)^4 - (1-x)^4\Bigr)^2.
\]
Choose $x = \alpha/(1 - \alpha) > 0$, so $(1-x)/(1+x) = 1 - 2\alpha \in (-1, 1)$. Setting $y := \frac{1}{2}\bigl(1 - (1 - 2\alpha)^4\bigr) \in (0, 1/2]$, we have $(1 - 2\alpha)^4 = 1 - 2y$, and hence
\[
\frac{B(x)}{(1+x)^8} = \frac{3}{8}\bigl(1 - (1 - 2y)\bigr)^2 = \frac{3}{2} y^2, \qquad
\frac{A(x)}{(1+x)^8} = \frac{1 + (1-2y)^2 + 6(1-2y)}{8} = 1 - 2y + \frac{1}{2} y^2.
\]

Under a uniform permutation $\pi \in S_{8m}$, the vector $\pi(e)$ is uniform over all $\binom{8m}{w}$ weight-$w$ vectors in $\F_2^{8m}$, of which $\binom{m}{d} [x^w]\bigl(B(x)^d A(x)^{m-d}\bigr)$ have even weight in every block and nonzero syndrome $j$ in exactly $d$ blocks. At $x = \alpha/(1-\alpha)$, the $k = w$ term maximizes $\binom{8m}{k} x^k$ in $(1+x)^{8m}$, so $\binom{8m}{w} \ge \frac{1}{8m+1} \frac{(1+x)^{8m}}{x^w}$. Using $[x^w] f(x) \le f(x)/x^w$ for any polynomial $f$ with nonnegative coefficients together with the elementary inequality $1 - 2y + \frac{1}{2}y^2 \le (1 - y)^2$, for $\theta = d/m$ we obtain
\begin{align*}
\Pr_\pi\bigl[e \in \mathcal{E}(\pi),\, |j_\pi(e)| = d\bigr]
&\le (8m + 1) \binom{m}{d} \left(\frac{B(x)}{(1+x)^8}\right)^d \left(\frac{A(x)}{(1+x)^8}\right)^{m-d} \\
&\le (8m + 1) \binom{m}{d} \left(\frac{3}{2}\right)^d \bigl(y^\theta (1 - y)^{1 - \theta}\bigr)^{2m}.
\end{align*}
Using $\binom{m}{d} \le 2^{m H_2(\theta)}$, we now maximize $y^\theta (1 - y)^{1 - \theta}$ over $y \in [0, 1/2]$. For $0 \le \theta \le 1/2$, the maximum occurs at $y = \theta$, where $y^\theta (1-y)^{1-\theta} = 2^{-H_2(\theta)}$, so the right-hand side is at most $(8m+1)\, 2^{-m(H_2(\theta) - \theta \log_2(3/2))}$. For $1/2 < \theta \le 1$, the function $y^\theta (1-y)^{1-\theta}$ is increasing on $[0, 1/2]$ and hence at most $1/2$, so the right-hand side is at most $(8m+1)\, 2^{-m(2 - H_2(\theta) - \theta \log_2(3/2))}$. Together, the two ranges prove~\eqref{eq:single-copy-perm}.

To combine two independent copies, we inspect the derivative of $\tilde{g}$. On $(0, 1/2)$, $\tilde{g}'(\theta) = \log_2\frac{1-\theta}{\theta} - \log_2\frac{3}{2}$, so $\tilde{g}$ is strictly increasing and concave on $[0, 2/5]$ (with $\tilde{g}(0) = 0$) and strictly decreasing on $[2/5, 1/2]$ to $\tilde{g}(1/2) = 1 - \frac{1}{2}\log_2\frac{3}{2} > \log_2(8/5)$. On $(1/2, 1)$, $\tilde{g}'(\theta) = \log_2\frac{\theta}{1-\theta} - \log_2\frac{3}{2}$ vanishes at $\theta = 3/5$, where $\tilde{g}$ attains its minimum on $[1/2, 1]$, namely $\tilde{g}(3/5) = 3 - \log_2 5 = \log_2(8/5)$. In particular, $\tilde{g}(\theta) \ge 0$ for all $\theta \in [0, 1]$, and $\tilde{g}(\theta) \ge \log_2(8/5)$ for all $\theta \in [2/5, 1]$.

It follows that $\tilde{g}(\theta_1) + \tilde{g}(\theta_2) \ge g(\tau)$ whenever $(\theta_1, \theta_2) \in [0, 1]^2$ satisfies $\theta_1 + \theta_2 > \tau$. Indeed, if $\max(\theta_1, \theta_2) \ge 2/5$, then $\tilde{g}(\theta_1) + \tilde{g}(\theta_2) \ge \log_2(8/5) \ge g(\tau)$. If instead $\theta_1, \theta_2 < 2/5$, set $\theta_2' := \min(\theta_2, 2/5 - \theta_1) \le \theta_2$. Because $\tilde{g}$ is increasing and concave on $[0, 2/5]$ with $\tilde{g}(0) = 0$, it is subadditive on $[0, 2/5]$, so $\tilde{g}(\theta_1) + \tilde{g}(\theta_2) \ge \tilde{g}(\theta_1) + \tilde{g}(\theta_2') \ge \tilde{g}(\theta_1 + \theta_2') \ge \tilde{g}(\tau) = g(\tau)$.

Finally, $|j_\pi(e) + j_{\pi'}(e')| > \tau m$ implies $|j_\pi(e)| + |j_{\pi'}(e')| > \tau m$. By independence, we multiply~\eqref{eq:single-copy-perm} for $\pi$ and $\pi'$ and sum over the at most $(m+1)^2$ pairs $(d_1, d_2) \in \{0, \dots, m\}^2$ with $d_1 + d_2 > \tau m$. Since $\tilde{g}(d_1/m) + \tilde{g}(d_2/m) \ge g(\tau)$ for every such pair, this completes the proof.
\end{proof}

{\small\raggedright
\newcommand{\etalchar}[1]{$^{#1}$}

}

\end{document}